\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newcommand{\R}{\mathbb{R}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Prefix signing of $\ell_1$-bounded vectors in few coordinates}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Given vectors $v_1,\dots,v_n\in\R^m$ of $\ell_1$ norm at most one, the prefix Beck--Fiala problem asks for signs $\varepsilon_i\in\{\pm1\}$ such that all prefix sums $\sum_{i\le k}\varepsilon_i v_i$ have small $\ell_\infty$ norm. Let $D(m)$ be the smallest bound that works for all finite sequences. We show that $D(2)=3/2$ exactly. For more coordinates we give lower bounds: $D(3)\ge 49/32$, and in general $D(k+2)\ge (4k+3)^2/(2(4k^2+k+3+4k\sqrt{k+3}))$, which equals $21/2-4\sqrt5\approx1.557$ for four coordinates and tends to $2$ as $k$ grows. The lower bounds come from a construction that adds one coordinate at a time. The upper bound for two coordinates is a short case analysis on an invariant that keeps a pair of vectors whose four signed sums all lie in a fixed box. Exact dynamic programming over all signs confirms the lower-bound sequences on instances up to one million vectors. The upper bounds for three or more coordinates and the exact values there are not determined. All proofs are on paper; nothing is formalized in Lean.
\end{abstract}

\section{Introduction}
For vectors $v_1,\dots,v_n\in\R^m$ with $\norm{v_i}_1\le1$, the prefix Beck--Fiala problem asks for signs with all prefix sums small in $\ell_\infty$. The best general bounds are of order $\sqrt{\log n}$, and the question of a dimension-free bound was raised in connection with flow time scheduling, where it suffices to treat vectors with at most two nonzero entries~\cite{BRS}. For sparsity two, a constant bound has now been shown, with a very large constant~\cite{LR,Wang}. For general sparsity $s$, lower bounds growing with $s$ are known~\cite{CS}, and the planar sign-sequence constant is $2$ when vectors and prefix sums are measured in the same norm~\cite{LM}.

This paper asks for the exact value of the best constant when the number of coordinates is small. Write $D(m)$ for the smallest $D$ such that for every $n$ and all $v_1,\dots,v_n\in\R^m$ with $\norm{v_i}_1\le1$ there are signs with every prefix sum of $\ell_\infty$ norm at most $D$. For $m=2$ every vector of $\ell_1$ norm at most one has at most two nonzero entries, so $D(2)$ is the sparsity-two problem with two coordinates.

\paragraph{Contributions.}
\begin{enumerate}
\item $D(2)=3/2$ (Theorem~\ref{thm:two}). The lower bound is an explicit family; the upper bound is an invariant argument with a short case analysis. The bound $D(2)\le 2$ follows from~\cite{LM} applied to the max norm, since the $\ell_1$ ball lies in the $\ell_\infty$ ball; the value $3/2$ is new to our knowledge.
\item $D(m)$ is strictly larger for $m\ge3$ than for $m=2$: $D(3)\ge 49/32$ and, for $m=k+2$, the closed-form lower bound of Theorem~\ref{thm:many} (Section~\ref{sec:many}), which tends to $2$.
\item Exact computer checks of the constructions (Section~\ref{sec:checks}).
\end{enumerate}
No upper bound better than a constant is claimed for $m\ge3$, and the exact values there remain open.

\section{Two coordinates}
\begin{theorem}\label{thm:two} $D(2)=3/2$.\end{theorem}
For a vector $u$ write $|u|=\norm{u}_1$.
\subsection{Lower bound}
Let $0<g<1$, $s=(1-g)/2$, $v_1=(s,0)$ and $w_k=(1-g,(-1)^kg)$ for $k=1,\dots,K$, with $Kg\ge 3s$. All vectors have $\ell_1$ norm at most $1$.

Suppose some signs keep all prefixes at $\ell_\infty$ norm at most $C<3s$. We claim that after $v_1,w_1,\dots,w_k$ the prefix sum equals, up to a global sign, $((-1)^ks,kg)$. For $k=0$ this is $\pm(s,0)$. Assume it for $k$ and, by symmetry, take the plus sign. Adding $\varepsilon w_{k+1}$ changes the first coordinate by $2\varepsilon s$. For $\varepsilon=(-1)^k$ the first coordinate becomes $(-1)^k3s$, of absolute value $3s>C$, which is not allowed. For $\varepsilon=-(-1)^k$ it becomes $(-1)^{k+1}s$ and the second coordinate becomes $kg-(-1)^k(-1)^{k+1}g=(k+1)g$. This proves the claim. At $k=K$ the second coordinate is $Kg\ge3s>C$, a contradiction. So every choice of signs has a prefix of norm at least $3(1-g)/2$, and letting $g\to0$ gives $D(2)\ge3/2$.

\subsection{Upper bound}
Let $Q=[-3/2,3/2]^2$, $R_0=\{0\}$ and $R_{k+1}=\{p\pm v_{k+1}:p\in R_k\}\cap Q$. Then $R_k$ is the set of signed sums of $v_1,\dots,v_k$ all of whose prefixes lie in $Q$, and it suffices to show $R_n\ne\emptyset$.

A pair $(a,b)$ of vectors in $\R^2$ is \emph{good} if $|a|,|b|\le1$ and $|a_c|+|b_c|\le3/2$ for $c=1,2$. For a good pair all four points $\pm a\pm b$ lie in $Q$, because the largest absolute value of coordinate $c$ among them is $|a_c|+|b_c|$.

\begin{lemma}\label{lem:inv} For every $k$ there is a good pair $(a,b)$ with all four points $\pm a\pm b$ in $R_k$.\end{lemma}
\begin{proof}
For $k=0$ take $a=b=0$. Assume $(a,b)$ serves $k$ and let $v=v_{k+1}$. Every point of $(\pm a\pm b\pm v)\cap Q$ lies in $R_{k+1}$. So it suffices to find a good pair $(a',b')$ such that each of the four points $\pm a'\pm b'$ has the form $\pm a\pm b\pm v$; these points lie in $Q$ since the pair is good, hence in $R_{k+1}$. The choice $b'=0$ is allowed.

The vectors $a,b,v$ are linearly dependent. Divide a nontrivial relation by a coefficient of largest absolute value, then rename and flip signs; this does not change the set of points $\pm a\pm b\pm v$. We obtain $\{x,y,z\}=\{a,b,v\}$ up to signs, all of $\ell_1$ norm at most $1$, with
\[x=Ay+Bz,\qquad 0\le B\le A\le1.\]
Zero vectors, parallel vectors and ties cause no exception. In every case below each of $a,b,v$ is used exactly once with coefficient $\pm1$, so the four points of the new pair are among $\pm a\pm b\pm v$.

\emph{Case 1: $A+B\ge1$.} Take $a'=x-y-z=-(1-A)y-(1-B)z$ and $b'=0$. Then $|a'|\le2-A-B\le1$, so both loads are at most $1$ and the pair is good.

\emph{Case 2: $A+B<1$.} Then $B<1/2$, and $x-y=-(1-A)y+Bz$ has norm at most $1-A+B\le1$. If $(x-y,z)$ is good, take it. Otherwise one coordinate, say the first (swapping coordinates is a symmetry; if both fail either may be chosen, since every subcase below bounds both loads of the new pair), has $|x_1-y_1|+|z_1|>3/2$. Put $Y=|y_1|$, $Z=|z_1|$ and $m=\min(Y,Z)$. Since the norms are at most $1$, $|y_2|\le1-Y$ and $|z_2|\le1-Z$.

\emph{Case 2a: $y_1z_1\ge0$.} Then $|x_1-y_1|\le\max((1-A)Y,BZ)$. As $BZ+Z<3/2$ we get $(1-A)Y+Z>3/2$. Hence $Y>1/2$, $Z>1/2$, $A<1/2$ and $AY<Y+Z-3/2\le m-1/2$. Take the pair $(x,y-z)$. Its norm: $|y-z|\le|Y-Z|+(1-Y)+(1-Z)=2-2m<1$. Load~1 is at most $AY+BZ+|Y-Z|<(m-1/2)+1/2+|Y-Z|=\max(Y,Z)\le1$. Load~2 is at most $A(1-Y)+B(1-Z)+(2-Y-Z)<1/4+1/4+1/2=1$.

Otherwise $y_1z_1<0$, so $|x_1-y_1|=(1-A)Y+BZ$ and
\begin{equation}\label{eq:star}(1-A)Y+(1+B)Z>3/2.\end{equation}

\emph{Case 2b: $m\ge1/2$.} Take $(x,y+z)$. Norm: $|y+z|\le|Y-Z|+2-Y-Z=2-2m\le1$. Load~1: $|AY-BZ|+|Y-Z|\le1+1/2$. Load~2: at most $A(1-Y)+B(1-Z)+(2-Y-Z)\le(A+B)/2+1<3/2$.

\emph{Case 2c: $Z<1/2$.} By \eqref{eq:star}, $(1-A)Y>3/2-(1+B)/2=1-B/2\ge1-A/2\ge1-A$, and $1-A>0$, so $Y>1$, which is impossible.

\emph{Case 2d: $Y<1/2\le Z$.} Take $a'=x-y-z$ and $b'=0$. The first coordinates of $(1-A)y$ and $(1-B)z$ have opposite signs, so $|a'|\le(2-A-B)-2\min((1-A)Y,(1-B)Z)$. By \eqref{eq:star} and $Z\le1$, $(1-A)Y>3/2-(1+B)=1/2-B\ge(1-A-B)/2$ using $B\le A$. As $Z\ge1/2$, $(1-B)Z\ge(1-B)/2\ge(1-A-B)/2$. So $|a'|\le1$, both loads are at most $1$, and the pair is good.

The cases are exhaustive: $y_1z_1\ge0$ is 2a, and $y_1z_1<0$ splits into $m\ge1/2$ (2b), $Z<1/2$ (2c) and $Y<1/2\le Z$ (2d).
\end{proof}
Since $R_n$ contains the four points $\pm a\pm b$, it is nonempty, so some choice of signs has all prefixes in $Q$. Hence $D(2)\le3/2$, which proves Theorem~\ref{thm:two}.

\section{More coordinates}\label{sec:many}
A finite sequence $S$ in $\R^n$ with $\ell_1$ norms at most $1$ is \emph{$(\rho,C)$-forcing} if for every choice of signs some prefix has first coordinate of absolute value above $\rho$, or some other coordinate of absolute value above $C$.

\begin{lemma}[base]\label{lem:base} In $\R^2$ the sequence $v_1,w_1,\dots,w_K$ of the lower bound is $(\rho,C)$-forcing for every $\rho<3s=3(1-g)/2$ as soon as $Kg>C$.\end{lemma}
\begin{proof} If all prefixes have $|x|\le\rho<3s$, the argument of the lower bound shows that the first coordinate is $\pm s$ after every step, the signs of the $w_k$ are forced, and the second coordinate has absolute value $kg$ after $w_k$; at $k=K$ it exceeds $C$.\end{proof}

\begin{lemma}[one more coordinate]\label{lem:add} Let $S$ be $(\rho,C)$-forcing in $\R^n$, $0<u<1$, $\lambda=(1-u)/u$, $0<c<1$, and $L$ a positive integer with $Lc\ge2$. Let $S^+$ in $\R^{n+1}$ be $S$ with a new coordinate $y$ (zero on all vectors of $S$) and with the block $B=d,(1-c)d,d,(1-c)d,\dots$ ($L$ pairs), $d=(1-u)e_x-ue_y$, inserted after every vector of $S$. All $\ell_1$ norms are at most $1$, and $S^+$ is $(\rho^+,C)$-forcing whenever $\rho^++\lambda(C-u(2-c))\le\rho$.\end{lemma}
\begin{proof}
Suppose some signing of $S^+$ has $|x|\le\rho^+$ and all other coordinates (including $y$) of absolute value at most $C$ on all prefixes. Put $H=ux+(1-u)y$. Then $H(d)=0$, and the vectors of $S$ have $y=0$, so $H$ is constant on each block and equals $uX$ there, where $X$ is the signed sum of the first coordinates of the vectors of $S$ used so far.

Inside a block (the start counts as a position of the block) the prefix sums are $(\text{start})+td$. If the two signs of some pair agree, $t$ changes by $2-c$ over that pair. If all pairs have opposite signs but two neighbouring signs from different pairs agree, $t$ changes by $2-c$ over those two steps. Otherwise the signs alternate along the whole block and $t$ changes by $Lc\ge2$ in total. In every case $t$, and hence $y$, has range at least $u(2-c)$ over the block. So some prefix of the block has $y\le C-u(2-c)$ and some has $y\ge-(C-u(2-c))$; at both, $|x|\le\rho^+$. Hence $|H|\le u\rho^++(1-u)(C-u(2-c))$, that is $|X|\le\rho^++\lambda(C-u(2-c))\le\rho$. Every vector of $S$ is followed by a block, so this holds after every step of $S$. The other coordinates of the prefixes of $S$ are those of $S^+$ and are at most $C$. So the signing restricted to $S$ has no prefix with $|x|>\rho$ or another coordinate above $C$, contradicting that $S$ is forcing.
\end{proof}

\begin{theorem}\label{thm:many} For $k\ge1$ and $t>0$ let $C_k(t)=\dfrac{3/2+2kt/(1+t)}{1+kt}$. Then $D(k+2)\ge C_k(t)$ as a supremum, hence
\[D(k+2)\ \ge\ \max_{t>0}C_k(t)=\frac{(4k+3)^2}{2\bigl(4k^2+k+3+4k\sqrt{k+3}\bigr)},\]
attained at $t=(2\sqrt{k+3}-3)/(4k+3)$. Every vector in the construction has at most two nonzero entries.\end{theorem}
\begin{proof}
Apply Lemma~\ref{lem:add} $k$ times to the base with the same $u=1/(1+t)$, adding the coordinates $y_1,\dots,y_k$ in turn; each time the blocks of earlier levels are ordinary vectors of the current sequence and are followed by the new block. Take $\rho_k=C$ and $\rho_{j-1}=\rho_j+\lambda(C-u(2-c))$, so $\rho_0=C+k\lambda(C-u(2-c))$. The base needs $\rho_0<3(1-g)/2$ and $Kg>C$. The final sequence is then $(C,C)$-forcing, that is, every signing has a prefix of $\ell_\infty$ norm above $C$, whenever $C(1+k\lambda)<\tfrac32(1-g)+k\lambda u(2-c)$. In the limit $g,c\to0$ this reads $C(1+k\lambda)<3/2+2k\lambda u=3/2+2kt/(1+t)$ with $t=\lambda$, so suitable $g,c>0$ and integers $K,L$ exist for every $C<C_k(t)$. Writing $C_k(t)=(3+(4k+3)t)/(2(1+t)(1+kt))$, the derivative vanishes at the stated $t$, which gives the closed form.
\end{proof}
For $k=1$ the maximum is at $t=1/7$ ($u=7/8$) and equals $49/32$. The next values are in Table~\ref{tab:vals}. Taking $t=k^{-1/2}$ shows $C_k(t)\to2$ as $k\to\infty$, so these bounds approach $2$ from below; none reaches $2$.
\begin{table}[h]\centering
\begin{tabular}{ccc}\toprule
$m$ & lower bound on $D(m)$ & value\\\midrule
2 & $3/2$ (exact) & 1.5\\
3 & $49/32$ & 1.53125\\
4 & $21/2-4\sqrt5$ & 1.55728\\
5 & $21/4-\tfrac32\sqrt6$ & 1.57577\\
6 & $71/18-\tfrac89\sqrt7$ & 1.59267\\
7 & $27/8-\tfrac54\sqrt2$ & 1.60723\\
8 & $81/50$ & 1.62\\\bottomrule
\end{tabular}\caption{Lower bounds of Theorem~\ref{thm:many}.}\label{tab:vals}
\end{table}

\section{Computer checks}\label{sec:checks}
All checks decide exactly, for a fixed integer sequence, whether some choice of signs keeps all prefix sums inside a given box, by propagating the set of reachable prefix sums.
\begin{itemize}
\item For $D(2)$: the family of Section~2 for $g\in\{1/2,1/3,1/4,1/5,1/10,1/25,1/50\}$ has value exactly $3(1-g)/2$; the induction step of Lemma~\ref{lem:inv} was coded case by case with every inequality asserted and checked on all triples up to sign on grids with denominators $1$ to $4$ and on over $600{,}000$ random rational triples; the complete reachable-set search on these grids closes, so no sequence on them has value above $3/2$.
\item For $D(3)$: with unit $1/16$ ($u=3/4$, $g=1/4$, $c=1/2$, $L=4$, $K=8$) the value is exactly $9/8$, equal to the bound of the proof. With unit $1/12800$, $u=7/8$, $g=1/80$, $c=1/10$, $L=22$, $K=124$ (5625 vectors) the value is exactly $241/160=1.50625$.
\item For four coordinates: with unit $1/32$, $u=7/8$, $g=1/16$, $c=1/4$, $L=8$, $K=23$ (6936 vectors) the value is exactly $46/32$, above the bound $413/288$. With unit $1/3400$, $u=15/17$, $g=1/100$, $c=1/20$, $L=40$, $K=154$ (1\,016\,955 vectors) the box of half-width $5218/3400\approx1.5347$ is left empty, so the value exceeds $1.5347>49/32$.
\end{itemize}
These checks support the constructions; the proofs above do not rely on them.

\section{Scope and limits}
The exact value is proved for two coordinates only. For three or more coordinates only lower bounds are shown, and the constants $49/32$ and $C_k$ are suprema that are not claimed to be attained. Whether some finite sequence has value exactly $3/2$ in the plane is not determined. The signs may depend on the whole sequence; the results say nothing about online sign choices. All proofs are on paper; no Lean proof exists for these statements. Scripts for the exact checks are in the repository \texttt{github.com/ssenge/LAIF}, folder \texttt{laif/prefix-beck-fiala-two-coordinates}.

\section*{Use of AI}
Claude Sonnet 5.5 and Claude Opus 5.6 were used for literature search, derivations, code for the exact checks and drafting. The author is responsible for the content.

\end{document}